\documentclass[11pt,twoside,letterpaper]{article}

\newcommand{\AuthorName}{Krishiv Vaid}
\newcommand*{\Affiliation}{University of Waterloo}
\newcommand*{\AuthorEmail}{kvaid@uwaterloo.ca}
\date{}

\usepackage[textwidth=6.05in,textheight=8.75in,centering,
            headheight=14pt,headsep=19pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,microtype,fancyhdr,iftex}
\usepackage[hidelinks,hypertexnames=false,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Sorting Pairs in Bins: Exact Values Through 39 and a Recurrence for Odd Sizes},
  pdfauthor={\AuthorName},
  pdfsubject={Combinatorics, OEIS A013927},
  pdfkeywords={adjacent transpositions, reduced words, permutation sorting}
}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.2ex plus -.7ex minus -.2ex}{1.6ex plus .3ex}%
  {\normalfont\centering\large\scshape}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.5ex plus -.5ex minus -.2ex}{.9ex plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\long\def\@makecaption#1#2{%
  \vskip\abovecaptionskip
  \begingroup\small
    \sbox\@tempboxa{\textsc{#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textsc{#1.}\enspace #2\par
    \else
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\newcommand{\ifprovided}[2]{\ifx#1\@empty\else#2\fi}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\ifXeTeX
  \newcommand{\extractmath}[2]{%
    #2}
\else
  \usepackage{accsupp}
  \newcommand{\extractmath}[2]{%
    \BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}
\fi
\newcommand{\boundaryblock}{s_{2i}\quad s_{2i-1}^{\alpha}\quad s_{2i+1}^{\beta}.}

\ifXeTeX
  \DeclareFontFamily{TU}{paperfixed}{\hyphenchar\font=-1}
  \DeclareFontShape{TU}{paperfixed}{m}{n}{<-> \UnicodeFontFile{lmmono10-regular}{}}{}
  \newcommand{\codefont}{\fontfamily{paperfixed}\selectfont}
\else
  \newcommand{\codefont}{\ttfamily}
\fi
\newcommand{\row}[8]{#1&#2&#3&#4&#5&#6&#7&#8\\}
\newcommand{\cert}[2]{\par\nointerlineskip\vskip4pt
  \hbox to \linewidth{\small\textbf{#1 bins}\hfill #2 exchanges}\nobreak\vskip1pt}
\newcommand{\linecode}[1]{\nointerlineskip
  \hbox{\fontsize{8}{9}\codefont\vrule height 6.35pt depth 2.15pt width 0pt #1}}
\newcommand{\codeline}[1]{\par\noindent\hspace*{1.6em}{\footnotesize\codefont #1}\par}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Sorting Pairs in Bins: Exact Values Through 39 and a Recurrence for Odd Sizes}{title}
\begin{center}
  {\huge\bfseries Sorting Pairs in Bins:\\[3pt]
   Exact Values Through 39 and a\\[3pt]
   Recurrence for Odd Sizes\par}
  \vspace{12pt}
  {\large\scshape\AuthorName\par}
  \ifprovided{\Affiliation}{\smallskip{\small\Affiliation\par}}
  \ifprovided{\AuthorEmail}{{\small\href{mailto:\AuthorEmail}{\expandafter\nolinkurl\expandafter{\AuthorEmail}}\par}}
\end{center}
\medskip
\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}
               \setlength{\topsep}{0pt}\setlength{\parsep}{4pt}}
\item[]\small
\textsc{Abstract.}\enspace
We determine the minimum number of adjacent exchanges needed to reverse a row of $n$ bins containing two identical cards each, for every $n$ through 39. More generally, when $n\ge 2$ and the odd part of $n-1$ is at most 37, the minimum is $\lceil n(2n-1)/3\rceil$ except at $n=6$, where it is 23. We show that an optimal solution can begin with a complete sweep. It follows that the excess over the lower bound cannot increase under $m\mapsto 2m-1$. The proof combines this recurrence with 19 explicit certificates and a finite exclusion at six bins.

\end{list}

\section{Introduction}
In Winkler's puzzle~\cite{ref1,ref2}, bin $i$ starts with two copies of card $i$. A move exchanges one card from each of two adjacent bins. Let $a(n)$ be the minimum number of moves needed to reverse the order of the bins. The order within each bin is immaterial.

The sequence is OEIS A013927~\cite{ref3}. Ito, Teruyama and Yoshida~\cite{ref4} gave a recursive algorithm using fewer than $2n^2/3$ moves and proved optimality for $n=2^j+1$. Strehler~\cite{ref5} supplied certificates for 9 through 23, 25 and 27, listing 24 as the first open size in that preprint. We give a 376-move solution at 24 and prove it optimal.

\begin{theorem}\label{main}
For $n\ge 2$, write $n-1=q\cdot 2^j$ with $q$ odd and $j\ge 0$. If $q\le 37$ and $n\ne 6$, then
\[
 a(n)=B(n)=\lceil n(2n-1)/3\rceil.
\]
Moreover, $a(1)=0$ and $a(6)=23$. These cases determine every term through 39.
\end{theorem}

\begin{table}[htbp]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
\row{Bins}{Moves}{Bins}{Moves}{Bins}{Moves}{Bins}{Moves}
\midrule
\row{24}{376}{28}{514}{32}{672}{36}{852}
\row{25}{409}{29}{551}{33}{715}{37}{901}
\row{26}{442}{30}{590}{34}{760}{38}{950}
\row{27}{477}{31}{631}{35}{805}{39}{1001}
\bottomrule
\end{tabular*}
\caption{Exact minima for 24 through 39 bins.}
\end{table}

The first size outside Theorem~\ref{main} is 40. The conjecture that 6 is the only exception for $n\ge 2$ remains unresolved. Theorem~\ref{lift} and the certificate for 11 reduce it to the even sizes.

\section{From exchanges to reduced words}
Relabel each card by its destination, so the starting labels decrease and the desired labels increase. A boundary $i$ separates bins $i$ and $i+1$. A boundary word records only the indices at which exchanges occur. The following rule recovers an optimal choice of cards.

\begin{lemma}[greedy replay]\label{replay}
For any solving word, exchange the largest label on the left with the smallest on the right whenever the former exceeds the latter. Skip the boundary otherwise. This replay solves the puzzle. A shortest word has no skipped boundary.
\end{lemma}

\begin{proof}
Fix a threshold $t$ and let $F_i$ count the labels greater than $t$ among the first $i$ bins, with $F_0=0$. Only $F_i$ can change at boundary $i$. The greedy rule assigns it the value
\[
 \max\{ F_{i-1}, F_{i+1}-2, F_i-1\}.
\]
Indeed, it decreases by one precisely when the left bin has a label above the threshold and the right bin has a label at or below it. Otherwise one of the first two terms equals $F_i$.

Every other exchange gives at least this value. The first term counts labels above $t$ in the untouched prefix. The second uses the capacity of the right bin, and the third bounds the change. The maximum is nondecreasing in all three arguments. By induction the greedy prefix counts never exceed those of the original replay. At the goal all labels above $t$ occupy the rightmost available slots. This minimizes every prefix count, forcing equality for every threshold and prefix. These counts determine every bin. A skip in a shortest word would give a shorter solution.
\end{proof}

\subsection{A block of at most three adjacent transpositions}
Start with distinct ranks $2n,2n-1,\ldots,1$. Ranks $2i-1$ and $2i$ both represent destination $i$. The positions in bin $i$ are $2i-1$ and $2i$. Write $s_k$ for the transposition of positions $k$ and $k+1$. Read the block from left to right, with exponents $\alpha,\beta\in\{0,1\}$.
\[
 \extractmath{0073005F007B00320069007D00200073005F007B00320069002D0031007D005E007B03B1007D00200073005F007B00320069002B0031007D005E007B03B2007D002E}{%
  \boundaryblock}
\]
The first transposition exchanges cards. The other two reorder the touched bins for free. The full block $P_i$ has both exponents one and acts by
\[
 (a,b\mid c,d)\ \mapsto\ (c,a\mid d,b).
\]

\begin{proposition}\label{blocks}
For $n\ge 2$, $a(n)$ is the fewest such blocks in a reduced expression for reversal of $2n$ ranks. Here reduced means that every adjacent transposition removes one inversion from the descending start.
\end{proposition}

\begin{proof}
Any such factorization gives a legal solution. Conversely, replay a shortest word by Lemma~\ref{replay}. Keep the ranks in each touched bin increasing. An untouched bin has two copies of the same label, so either rank can represent the moving card. Thus the exchange across the boundary swaps inverted ranks, even if a bin was untouched. Sort the two resulting pairs, swapping only inverted pairs. Every bin is touched, since a card traveling from the first bin to the last visits all bins. Thus all ranks finish in order, and each transposition removes one inversion.
\end{proof}

\section{Lower bound and opening sweep}
The descending list has $n(2n-1)$ inversions. Since a block removes at most three, Proposition~\ref{blocks} gives Winkler's lower bound $a(n)\ge B(n)$. If equality holds, the total number of omitted optional transpositions must be
\[
 3B(n)-n(2n-1).
\]
It is zero for $n$ congruent to 0 or 2 modulo 3 and two for $n$ congruent to 1. In the latter case both omissions may occur in one block. This distinction matters when reusing a solution at a larger size.

\subsection{Putting a complete sweep first}
A sweep across $m$ bins uses the boundaries $1,2,\ldots,m-1$ in that order. We now show why requiring a sweep at the beginning does not increase the optimum.

\begin{lemma}[opening sweep]\label{sweep}
For every $m\ge 2$ there is a shortest solution beginning with the unmodified blocks $P_1,\ldots,P_{m-1}$. After that sweep, the remaining instructions may be fixed slot exchanges and free reorderings within bins.
\end{lemma}

\begin{proof}
Use Lemma~\ref{replay} and realize each exchange as a transposition of two physical slots without reordering the slots. Distinguish the two copies of the maximum destination $m$. Track the first one to leave bin 1, favoring this copy when both are available to go right. It cannot move left because every exchange is strictly improving. While it occupies bin $j<m$, the next use of boundary $j$ must advance it. Its successive slots $c_1,\ldots,c_m$ thus determine the sweep $C$ of transpositions $(c_j,c_{j+1})$.

While the tracked card waits at bin $j$, call an exchange left or right according as its boundary is less than or greater than $j$. A left exchange uses only bins through $j$ and avoids $c_j$, so it misses all future sweep transpositions. A right exchange uses only bins beyond $j$, so it misses all past sweep transpositions. An earlier left exchange and a later right exchange also have disjoint supports because the tracked bin index never decreases. Include the exchanges after arrival in bin $m$ among the left exchanges.

Commuting disjoint transpositions gives chronological order $A,C,B$, where $A$ collects the right exchanges and $B$ the left ones. Let $D$ map each initial slot to its final slot. With functions composed right to left, $D=BCA$. Substituting $BC=DA^{-1}$ gives
\[
 (DAD^{-1})BC=D.
\]
The chronological order $C,B,DAD^{-1}$ has the same length and effect. Conjugation here maps every slot address through $D$. It preserves adjacency because $D$ maps each bin to its mirror bin. By Lemma~\ref{replay}, each exchange in $A$ crosses a boundary between adjacent bins. We may order the slots within each bin freely at the end.

Order the starting slots so that $c_1$ is second and every other $c_j$ is first in its bin. The copies in a starting bin are interchangeable. Execute each sweep exchange as $P_j$, keeping the tracked copy second as it advances. Update the remaining slot addresses after each free reordering. The length is unchanged.
\end{proof}

\section{Lifting a solution to an odd size}
\begin{theorem}\label{lift}
For every $m\ge 2$,
\[
 a(2m-1)\le a(m)+(2m-1)(m-1).
\]
In particular, if $\Delta(m)=a(m)-B(m)$, then $\Delta(2m-1)\le\Delta(m)$.
\end{theorem}

\begin{proof}
Put $n=2m-1$. We adapt the triangular sweeps of~\cite[Section 2.2]{ref4}. Write $R(i,b)$ for the chronological list $P_i,\ldots,P_{b-1}$. By Lemma~\ref{sweep}, take a shortest word on $m$ bins in the form $R(1,m)U$. Fix every slot instruction in $U$, including the free reorderings, so the word sorts the distinct ranks. On $n$ bins perform
\[
 T\,U\,T^{\mathrm{rev}},\qquad T=R(1,n)R(2,n-1)\cdots R(m-1,m+1).
\]
Use $U$ on the first $m$ bins. In $T^{\mathrm{rev}}$ reverse the order of the blocks, retaining each $P_i$.

For input pairs $(L_j,H_j)$, a sweep $R(i,b)$ carries $H_i$ to the right. It leaves $(L_{i+1},L_i)$ at $i$, $(L_{j+1},H_j)$ for $i<j<b$ and $(H_b,H_i)$ at $b$. Starting from descending ranks, after $t$ sweeps the still active pairs at $t<j\le n-t$ are therefore
\[
 (2(n-j-t+1),\,2(n-j)+1).
\]
This follows by induction, since each sweep shifts the first coordinates left by one in the interior and preserves the second coordinates there. Reading off the two endpoints at each sweep gives the following state $X$ after $T$.
\[
 X_j=(4(m-j),4(m-j)+2)\quad (j<m),\qquad X_m=(2,2m-1),
\]
\[
 X_{m+r}=(n-2r,n+2r)\qquad (1\le r<m).
\]

On positions, $S$ swaps the slots within each bin. On values, $F$ replaces each even rank $u$ by $2n+2-u$ and each odd rank $u$ by $2n-u$. Both are involutions. Since $F$ commutes with every position permutation, the involution $J=FS$ satisfies
\[
 \extractmath{004A00200050005F00690020004A0020003D0020005300200050005F0069002000530020003D00200050005F0069005E007B002D0031007D002000200028003100202264002000690020003C0020006E0029002E}{%
  J\,P_i\,J = S\,P_i\,S = P_i^{-1} \qquad (1\le i<n).}
\]
Indeed, $S\,P_i\,S$ sends $(a,b\mid c,d)$ to $(b,d\mid a,c)$ at the same boundary $i$. Since $J$ sends the descending list to the ascending list, applying it along $T$ gives a path of inverse blocks from the goal to $Y=J(X)$. Reversing this path gives $T^{\mathrm{rev}}$ from $Y$ to the goal.

Substitution gives $Y_j=X_j$ for $j>m$, while
\[
 Y_j=(4j-2,4j)\quad (j<m),\qquad Y_m=(2m-1,4m-2).
\]
Number the first $2m$ entries of $Y$ by position. In these numbers, $X_1$ is $(2m-2,2m)$, each $X_j$ for $1<j<m$ is $(2(m-j),2(m-j)+1)$, and $X_m$ is $(1,2m-1)$. This is exactly the state after $R(1,m)$ on the smaller descending list. Hence $U$ sends $X$ to $Y$.

The sweeps in $T$ have lengths $2m-2,2m-4,\ldots,2$, totaling $m(m-1)$. The construction costs $2m(m-1)+a(m)-(m-1)$ moves. The arguments of the ceilings in $B(2m-1)$ and $B(m)$ differ by the integer $(2m-1)(m-1)$, so subtracting the lower bound gives the claim.
\end{proof}

\section{The finite certificates}
\subsection{An example of the lift}
For four bins a shortest boundary word is \texttt{1231231212}. The initial sweep uses the first three letters. At seven bins the three sweeps of $T$ use the boundary lists \texttt{123456}, \texttt{2345} and \texttt{34}. The two middle states from Theorem~\ref{lift}, written as ordered pairs, are
\[
 X=(12,14)\ (8,10)\ (4,6)\ (2,7)\ (5,9)\ (3,11)\ (1,13),
\]
\[
 Y=(2,4)\ (6,8)\ (10,12)\ (7,14)\ (5,9)\ (3,11)\ (1,13).
\]
Numbering by positions in $Y$ changes the first four pairs of $X$ to $(6,8),(4,5),(2,3),(1,7)$. The last seven instructions of the four-bin solution, with boundaries \texttt{1231212}, sort these ranks. The result costs $12+7+12=31$ exchanges, attaining $B(7)$.

\subsection{How to check an upper bound}
The appendices print the 19 words used as bases of the induction. Read each across successive lines using the digit alphabet given there. Start with the rank list $2s,\ldots,1$ for size $s$. At a boundary $i$, replace the four entries $(a,b,c,d)$ beginning at position $2i-1$ by
\[
 (\min(a,c),\max(a,c),\min(b,d),\max(b,d)).
\]
This exchanges $b$ with $c$ and sorts each resulting pair. Record whether either pair needed to be flipped relative to $P_i$. When lifting a word, carry these choices with it as fixed permutations. Recomputing them on different labels would require a separate justification.

For each printed word the check gives the increasing list, exactly $B(s)$ letters and an initial sweep of full blocks. In particular the word for 24 has 376 letters, exhausting all $24\cdot47=1128$ inversions in triples. For 34 the word has 760 letters and two omissions, as $3\cdot760-34\cdot67=2$.

\subsection{The six-bin exception}
Greedy replay of \texttt{11232134543213254321432} sorts six bins in 23 moves. To rule out 22, use $6\cdot11=66$. Every block of a 22-move solution would be full by Proposition~\ref{blocks}. From the descending list, enumerate all paths of 11 full blocks that lose three inversions per step. From the ascending list, enumerate 11 inverse blocks gaining three per step. Deduplicate lists at each depth. Both resulting sets have 3,302 elements, and their intersection is empty.

For reproducibility, a forward step on $(a,b,c,d)$ requires $b>c$, $a>c$ and $b>d$. A backward step requires $a<b$, $c<d$ and $a<d$, and returns $(b,d,a,c)$. These inequalities test all three transpositions of the respective blocks. Any 22-step solution would supply a common midpoint, proving $a(6)=23$.

\section{Proof of Theorem~\ref{main} and scope}
\begin{proof}
For odd $q\le37$ other than 5, the appendices give a certificate for $q+1$. Each attains the lower bound by the check in Section 5. Under $m\mapsto 2m-1$, the number $m-1$ doubles. Iterating Theorem~\ref{lift} therefore gives equality for every $1+q\cdot 2^j$. Nonnegativity of the excess follows from Proposition~\ref{blocks}.

When $q=5$, the first size is 6. Its optimum is 23 by the separate exclusion. For $j\ge 1$ the size $1+5\cdot 2^j$ is obtained from the certified size 11 by $j-1$ lifts. A single bin needs no move. Finally $n-1\le38$ for $2\le n\le39$, so its largest possible odd part is 37.
\end{proof}

\subsection{What the computation establishes}
The constructive part uses 6,519 boundary symbols across the 19 base cases. The verifier also contains separate words at 31, 35, 41 and 57. They give respectively 631, 805, 1,107 and 2,147 moves. Theorem~\ref{main} covers each of these four sizes independently of those extra words.

We also checked the exclusion for six bins directly in the original puzzle. For each state we sorted the two entries in each bin and tried every boundary admitting an improving greedy exchange. We cached each state together with the number of steps remaining. Starting with 22 steps, this procedure visits 516,753 distinct state and depth combinations and finds no solution. Lemma~\ref{replay} makes the restriction to greedy exchanges sufficient.

\subsection{Finding the words}
We used sweeps to prescribe parts of the initial and final sequences, then searched for a connecting word. In a typical search, fix the starting slots of the middle stage and renumber their cards by their required positions at its end. Sorting that permutation completes the connection. If only full blocks remain, discard a transition unless it removes three inversions. Disjoint boundaries commute, which allows repeated orderings of the same exchanges to be avoided. When the ceiling leaves two omissions, we also tested blocks that omit internal transpositions.

These searches were heuristic. A failed search does not exclude a shorter word. The upper bounds depend only on replaying the printed certificates. The six-bin exclusions use the exhaustive procedures described separately above.

\subsection{The remaining question}
For any odd $n>1$, replacing $n$ by $(n+1)/2$ repeatedly reaches an even size. If it reaches 6, the previous size was 11, which is already certified. Thus the conjecture for all $n\ge 2$ is equivalent to its restriction to even $n\ge 40$, given the present results. In particular $B(40)=1054$ is a lower bound. The arguments here do not establish that this value is attained.

\newpage
\section{Reproducibility}
The accompanying programs use only the Python standard library. The following commands reproduce the verification, print the 24-bin solution with cards labeled by origin, and audit the manuscript and move lists, respectively.
\par\vskip4pt
\codeline{python3 winkler\_proof.py}
\codeline{python3 winkler\_proof.py 24 --moves}
\codeline{python3 audit.py}
\vskip5pt

The test set consists of sizes 1 through 39, the 23 stored base sizes and the first three lifts of each base size, with duplicates removed. The resulting 87 sizes reach 449 bins. The audit replays 879,034 printed exchanges and checks the final contents and move count at every size. For each size other than 1 and 6, it also expands the blocks and checks every inversion decrease. A seeded test exercises the sweep normalization in 1,055 cases, including tie choices and solving schedules containing redundant boundaries.

The proof uses the finite bases, the six-bin exclusion and the arguments of Sections 2 through 4. The larger replays and randomized checks test the implementation. They cannot establish an induction step by sampling.

\subsection*{Data availability}
The supplementary files include the code, boundary words and results for all 87 sizes.

\section*{Disclosure of assistance}
\begingroup\setlength{\baselineskip}{11.7pt}%
The author developed the approach, verified each theorem, proof, and finite certificate, and resolved the boundary-index ambiguity in Theorem~\ref{lift} concerning the relabeling. ChatGPT and OpenAI Codex were used alongside the author for heuristic certificate searches, LaTeX drafting, and the Python verification scripts.\par\endgroup
\vspace*{-6pt}

\begingroup
\small
\phantomsection
\endgroup

\clearpage
\appendix
\section{Boundary certificates for 2 through 28}
Join the lines for each size. Count from zero in the alphabet below, so \texttt{a} denotes 10 and \texttt{A} denotes 36. Zero is unused.
\par\vskip4pt
\codeline{0123456789abcdefghijklmnopqrstuvwxyzABCDEFGHIJKLMNOPQRSTUVWXYZ}
\vskip4pt
\cert{2}{2}
\linecode{11}
\cert{4}{10}
\linecode{1231231212}
\cert{8}{40}
\linecode{1234567345621234534232165476543234546123}
\cert{10}{64}
\linecode{1234567891321457687654345678923456781234567823456754321432365465}
\cert{11}{77}
\linecode{123456789a124327654389567876543564549a876897876512345678912345678234567123465}
\cert{12}{92}
\linecode{123456789ab23456789a34567894567876215234356214532434235768765987654a9876543ba9876543271234}
\linecode{56}
\cert{14}{126}
\linecode{123456789abcd1232435467856765ba98765434c5abcd9a98765bca7898767bab989a123456789abc123456789}
\linecode{ab23456789a1234567893456784567213654}
\cert{16}{166}
\linecode{123456789abcdef3456789abcde456789abcd56789abc6789ab789aa4321354656789457632345678745632435}
\linecode{43256978aba987cba9876dcba98765edcba987654fedcba98765431234567898abcde1234567}
\cert{18}{210}
\linecode{123456789abcdefgh23456789abcdefg3456789abcdef456789abcde56789abcd6789abc9ab89a321783243567}
\linecode{4567898453243675654321234567563454387a9ba98cba987dcba9876edcba98765fedcba987654gfedcba9876}
\linecode{543hgfedcba98765432b123456789a}
\cert{20}{260}
\linecode{123456789abcdefghij23456789abcdefghi3456789abcdefgh456789abcdefg56789abcdef6789abcde789abc}
\linecode{d89abcba4321923456789a76543215465324367897865476567873243546542365987bacba9dcba98edcba987f}
\linecode{edcba9876gfedcba98765hgfedcba987654ihgfedcba9876543jihgfedcba98765432b123456789a}
\cert{22}{316}
\linecode{123456789abcdefghijkl1876543421536765489876534768dcbaedcba9fedcba98gfedcba987hgfedcba9876i}
\linecode{hgfedcba98765jihgfedcba987654kjihgfedcba9876543cdefghijklb23456789abcdefghijk123456789abcd}
\linecode{efghijkihgfedcba987654321hgfedcba98765432gfedcba9876543fedcba987654edcba98765dcba9876cba98}
\linecode{7ba98a9edcbjihgfedcbadefghijghifghefgdefedcbdc}
\cert{24}{376}
\linecode{123456789abcdefghijklmn23456789abcdefghijklm3456789abcdefghijkl456789abcdefghijk56789abcde}
\linecode{fghij6789abcdefghi789abcdefgh89abcdefg9abcdefabcdedc54321b23456789abc987654321456789ab5678}
\linecode{9a6789734562435456327879a6898754345652768b743456a98dcedcbfedcbagfedcba9hgfedcba98ihgfedcba}
\linecode{987jihgfedcba9876kjihgfedcba98765lkjihgfedcba987654mlkjihgfedcba9876543nmlkjihgfedcba98765}
\linecode{432d123456789abc}
\cert{26}{442}
\linecode{123456789abcdefghijklmnop2156789abcd6789abc987a9865437654356787654a9babc9878de654675a989ab}
\linecode{a9cd87678bcba98567654a9bfegfedhgfedcihgfedcbjihgfedcbakjihgfedcba9lkjihgfedcba98mlkjihgfed}
\linecode{cba987nmlkjihgfedcba9876onmlkjihgfedcba98765323456789abcdefghijklmnop123456789abcdefghijkl}
\linecode{mno23456789abcdefghijklmnc123456789abmlkjihgfedcba987654321lkjihgfedcba98765432kjihgfedcba}
\linecode{9876543jihgfedcba987654ihgfedcba98765hgfedcba9876gfedcba987fedcba98edcba9dcbaijklm}
\cert{28}{514}
\linecode{123456789abcdefghijklmnopqr56789abcde6789abcd789abc89ab9a67897654658765432345768789abcde65}
\linecode{45f676a98978abcdabc9ab89a789678675654edcbagfhgfeihgfedjihgfedckjihgfedcblkjihgfedcbamlkjih}
\linecode{gfedcba9nmlkjihgfedcba98onmlkjihgfedcba987ponmlkjihgfedcba9876qponmlkjihgfedcba98765345678}
\linecode{9abcde123456789abcdefghijklmnopqrf23456789abcde123456789abcdefghijklmnopqfghijklmnoponmlkj}
\linecode{ihgfedcba987654321nmlkjihgfedcba98765432mlkjihgfedcba9876543lkjihgfedcba987654kjihgfedcba9}
\linecode{8765jihgfedcba9876ihgfedcba987hgfedcba98gfedcba9fedcbaedcbdclmno}
\clearpage
\section{Boundary certificates for 30 through 38}
Read these five words using the alphabet in Appendix A. The last word gives the base for $1+37\cdot 2^j$.
\par\vskip6pt
\cert{30}{590}
\linecode{123456789abcdefghijklmnopqrst456789abcdefghijklmnopqrs56789abcdefghijklmnopqr6789abcdefghi}
\linecode{jklmnopq789abcdefghijklmnop89abcdefghijklmno9abcdefghijklmnabcdefghijklmbcdefghijklcdefghi}
\linecode{jkdefghijefghifghgabcb9878656da798978a9bacba9864735645645efdcba7876987653456edcba987867354}
\linecode{b9acba98dcba987edcba9876fedcba98765123456789abcde23456789abcdfe1234567gfhgihgfedjihgfedckj}
\linecode{ihgfedcblkjihgfedcbamlkjihgfedcba9nmlkjihgfedcba98onmlkjihgfedcba987ponmlkjihgfedcba9876qp}
\linecode{onmlkjihgfedcba98765rqponmlkjihgfedcba987654srqponmlkjihgfedcba9876543tsrqponmlkjihgfedcba}
\linecode{98765432feghijklmnopqrs123456789abcdefghijklmnopqr}

\cert{32}{672}
\linecode{123456789abcdefghijklmnopqrstuv256789abcdefghijklmnopqrstu6789abcdefghijklmnopqrst789abcde}
\linecode{fghijklmnopqrs89abcdefghijklmnopqr9abcdefghijklmnopqabcdefghijklmnopbcdefghijklmnocdefghij}
\linecode{klmndefghijklmefghijklfghijkghijhi1876543gfedcba9876543256789abcdefgh6789abcdefg789abcdef8}
\linecode{9abcde9abcdabc789ab654765487659876589a789434765678769abcdefgbcdefabcdeh9abcdgf5a98978abcab}
\linecode{9a897846765edcbijihkjihglkjihgfmlkjihgfenmlkjihgfedonmlkjihgfedcponmlkjihgfedcbqponmlkjihg}
\linecode{fedcbarqponmlkjihgfedcba9srqponmlkjihgfedcba98tsrqponmlkjihgfedcba987utsrqponmlkjihgfedcba}
\linecode{9876vutsrqponmlkjihgfedcba987653456789abcdefgh23456789abcdefg123456789abcdefghijklmnopqrst}
\linecode{uhijklmnopqrst123456789abcdefghijklmnopqrs}
\cert{34}{760}
\linecode{123456789abcdefghijklmnopqrstuvwx456789abcdefghijklmnopqrstuvw56789abcdefghijklmnopqrstuv6}
\linecode{789abcdefghijklmnopqrstu789abcdefghijklmnopqrst89abcdefghijklmnopqrs9abcdefghijklmnopqrabc}
\linecode{defghijklmnopqbcdefghijklmnopcdefghijklmnodefghijklmnefghijklmfghijklghijkhijibcdca9b8a796}
\linecode{8765456e7345f8697a89babcdcb9abg87edcfedcb6a987867545634567hba987659876gfedacba987654cbdcba}
\linecode{9edcba98fedcba987123456789abcde23456789abcdhgfedcbba987654gfedcba9876534hg12345678ihjikjih}
\linecode{gflkjihgfemlkjihgfednmlkjihgfedconmlkjihgfedcbponmlkjihgfedcbaqponmlkjihgfedcba9rqponmlkji}
\linecode{hgfedcba98srqponmlkjihgfedcba987tsrqponmlkjihgfedcba9876utsrqponmlkjihgfedcba98765vutsrqpo}
\linecode{nmlkjihgfedcba987654wvutsrqponmlkjihgfedcba9876543xwvutsrqponmlkjihgfedcba98765432hgijklmn}
\linecode{opqrstuvw123456789abcdefghijklmnopqrstuv}
\cert{36}{852}
\linecode{123456789abcdefghijklmnopqrstuvwxyzcba987657898defcdba9bcdefghaba9cdecbadcbfgedcfede876543}
\linecode{298786543765469abc87987654a98bab9acdbc7687989ab6afedcdfgh79efedcb8a9gfedcba98ihgfedcba9857}
\linecode{65478ihgfedcba34567891jkjilkjihmlkjihgnmlkjihgfonmlkjihgfeponmlkjihgfedqponmlkjihgfedcrqpo}
\linecode{nmlkjihgfedcbsrqponmlkjihgfedcbatsrqponmlkjihgfedcba9utsrqponmlkjihgfedcba98vutsrqponmlkji}
\linecode{hgfedcba987wvutsrqponmlkjihgfedcba9876xwvutsrqponmlkjihgfedcba98765yxwvutsrqponmlkjihgfedc}
\linecode{ba98765423456789abcdefghijklmnopqrstuvwxyz23456789abcdefgh123456789abcdefghijklmnopqrstuvw}
\linecode{xyijklmnopqrstuvwxhijklmnopqrstuvwvutsrqponmlkjihgfedcba987654321utsrqponmlkjihgfedcba9876}
\linecode{5432tsrqponmlkjihgfedcba9876543srqponmlkjihgfedcba987654rqponmlkjihgfedcba98765qponmlkjihg}
\linecode{fedcba9876ponmlkjihgfedcba987onmlkjihgfedcba98nmlkjihgfedcba9mlkjihgfedcbalkjihgfedcbkjihg}
\linecode{fedcjihgfedihgfehgfgonmlkjihmlkjipjqrstuvk}
\cert{38}{950}
\linecode{123456789abcdefghijklmnopqrstuvwxyzAB2654578967896785345678a9a34567897654ba9876543cbdcbaed}
\linecode{cba9fedcba98gfedcba987hgfedcba9876ihgfedcba98765jihgfedcba987654kjihgfedcba987654312345678}
\linecode{9ab12lkjmlkjinmlkjihonmlkjihgponmlkjihgfqponmlkjihgferqponmlkjihgfedsrqponmlkjihgfedctsrqp}
\linecode{onmlkjihgfedcbutsrqponmlkjihgfedcbavutsrqponmlkjihgfedcba9wvutsrqponmlkjihgfedcba98xwvutsr}
\linecode{qponmlkjihgfedcba987yxwvutsrqponmlkjihgfedcba9876zyxwvutsrqponmlkjihgfedcba98765Azyxwvutsr}
\linecode{qponmlkjihgfedcba987654lmnopqrstuvwxyzABk3456789abcdefghijklmnopqrstuvwxyzA23456789abcdefg}
\linecode{hijklmnopqrstuvwxyz123456789abcdefghijklmnopqrstuvwxyxwvutsrqponmlkjihgfedcba987654321wvut}
\linecode{srqponmlkjihgfedcba98765432vutsrqponmlkjihgfedcba9876543utsrqponmlkjihgfedcba987654tsrqpon}
\linecode{mlkjihgfedcba98765srqponmlkjihgfedcba9876rqponmlkjihgfedcba987qponmlkjihgfedcba98ponmlkjih}
\linecode{gfedcba9onmlkjihgfedcbanmlkjihgfedcbmlkjihgfedclkjihgfedkjihgfejihgfihgqprstsuvuorwvntutxw}
\linecode{vustsmrqrspqropqnopqrstsrqlutkmnoplmnopqrqsjklmnop}

\end{document}